\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{fullpage,mathpazo,courier,microtype}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{enumitem,needspace,placeins}
\usepackage{algorithm,algpseudocode}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{open}{Open Question}
\crefname{open}{open question}{open questions}
\Crefname{open}{Open Question}{Open Questions}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\SW}{\mathrm{SW}}
\newcommand{\eps}{\varepsilon}
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\makeatletter
\providecommand{\theHALG@line}{}
\renewcommand{\theHALG@line}{\thealgorithm.\arabic{ALG@line}}
\makeatother
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\title{\textbf{\boldmath An $O(\log\log n)$-Approximation for Truthful Combinatorial~Auctions with $n$ Submodular Bidders}}
\author{Nisarg Shah\\University of Toronto}
\makeatletter
\let\@date\@empty
\makeatother
\hypersetup{pdftitle={An O(log log n)-Approximation for Truthful Combinatorial Auctions with n Submodular Bidders},pdfauthor={Nisarg Shah}}

\begin{document}
\maketitle

\begin{abstract}
We study welfare maximization in combinatorial auctions with $n$ submodular bidders and $m$ items. The recent universally truthful mechanism of \citet{RS26} gives an $O(\log\log m)$-approximation. But the best known bound as a function of the number of bidders $n$, which is usually much smaller than $m$, was $O(n)$. We improve it to $O(\log\log n)$ using a polynomial-time universally truthful mechanism that also works when bidders arrive in uniformly random order. The key idea is to give some items away for free, which allows us to learn prices for the rest in $O(\log\log n)$ rounds.

When bidders arrive in a fixed known order and their valuations are drawn independently, we obtain a $(2+\eps)$-approximation with $O_\eps(\log\log n)$ samples per bidder, and an \mbox{$O(1+(\log\log n)/s)$-approximation} with any $s\ge 1$ samples per bidder.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

In a combinatorial auction, $m$ items are sold to $n$ bidders, each of whom has a private value for every bundle of items. How much of the optimal welfare can a truthful auction guarantee using only polynomial communication? For bidders with submodular valuations, the best known guarantee is an $O(\log\log m)$-approximation~\citep{RS26}, which degrades as the number of items grows. But there are usually many more items than bidders. For instance, Auction~107 of the US Federal Communications Commission offered 5,684 spectrum licenses to 57 qualified bidders.\footnote{See \url{https://auctiondata.fcc.gov/public/projects/auction107}.} We ask what can be guaranteed as a function of $n$ alone, for an arbitrarily large number of items.

A simple solution is to sell all items as a single bundle. We ask each bidder how much she values the set of all items, and sell it to the highest bidder at the second-highest bid. This guarantees at least a $1/n$ fraction of the optimal welfare. Indeed, some bidder contributes at least this much in an optimal allocation and values the entire set at least as much as her bundle. This argument works for any monotone valuations.

For the widely studied class of XOS valuations, under which the value of a bundle is the maximum of several nonnegative additive valuations for it, \citet{LSX26} recently showed that one cannot do better. For every fixed $n\ge 2$ and $\eps>0$, a \emph{universally truthful} auction, that is, a distribution over deterministic truthful auctions, that guarantees a $(1/n+\eps)$ fraction of the optimum requires exponential communication in the number of items. Thus, as a function of the number of bidders alone, the trivial guarantee is tight for XOS valuations.

\emph{Submodular} valuations, which exhibit diminishing marginal values, form a subclass of XOS valuations. For two submodular bidders, \citet{Qiu26} recently gave a universally truthful auction with polynomial communication that guarantees a $(\sqrt{5}-1)/2\approx 0.618$ fraction of the optimum, improving on $1/2$. For general $n$, however, no bound better than $O(n)$ was known as a function of $n$. We therefore ask the following question.

\begin{quote}
\emph{Can a universally truthful auction for $n$ submodular bidders achieve an $o(n)$-approximation, regardless of the number of items, using polynomial communication?}
\end{quote}

\subsection{Our Results}\label{sec:results}

We show that a doubly logarithmic dependence on $n$ suffices. Throughout, logarithms are to base two. In asymptotic bounds, we write $\log\log x$ for $1+\log_2\log_2(x+2)$ to accommodate small values of $x$.

\begin{theorem}\label{thm:main}
For $n$ bidders with monotone submodular valuations over $m$ items, there is a polynomial-time universally truthful mechanism that achieves an $O(\min\{\log\log n,\log\log m\})$-approximation to the optimal social welfare, even when the bidders arrive in uniformly random order. It makes at most one demand query and $O(m)$ value queries per bidder.
\end{theorem}

The guarantee for uniformly random arrivals refers to the secretary model, in which each bidder's allocation and payment must be decided upon her arrival. The $O(\log\log m)$ bound, which is the better of the two when $m<n$, matches that of \citet{RS26}.

As a function of $n$, \Cref{thm:main} improves the previous bound of $O(n)$ to $O(\log\log n)$. When $n\le m\le 2^{(\log n)^{O(1)}}$, this has the same order as $O(\log\log m)$. It is asymptotically better when the number of items is larger. For example, when $m=2^n$, the better of bundling and the mechanism of \citet{RS26} gives an $O(\log n)$-approximation, and when $m=2^{2^n}$, it gives an $O(n)$-approximation. Our bound is $O(\log\log n)$ in both cases.

\paragraph{Auctions with samples.}
The secretary model assumes a worst-case valuation profile and a uniformly random arrival order. In the prophet model, the bidders instead arrive in a fixed known order and their valuations are drawn independently from possibly different distributions. The seller does not know the distributions but can obtain independent samples from them before the auction. The benchmark is the expected optimal welfare, where the optimal allocation is computed after seeing all the realized valuations.

\begin{theorem}\label{thm:samples}
For $n$ bidders with independent monotone submodular valuations over $m$ items arriving in any fixed known order, there is a universally truthful mechanism that, given $s\ge 1$ samples per bidder, achieves an $O(1+\min\{\log\log n,\log\log m\}/s)$-approximation to the expected optimal welfare. It runs in time polynomial in $n$, $m$ and $s$, and makes at most one demand query to each arriving bidder.
\end{theorem}

Thus, one sample suffices for the approximation factor in \Cref{thm:main}, and $O(\log\log n)$ samples suffice for a constant approximation. Our next result shows that $O_\eps(\log\log n)$ samples suffice to get arbitrarily close to the best possible constant.

\begin{theorem}\label{thm:half}
In the setting of \Cref{thm:samples}, for every $0<\eps\le 1$, there is a universally truthful mechanism that achieves a $(2+\eps)$-approximation to the expected optimal welfare using $O(\eps^{-2}(\min\{\log\log n,\log\log m\}+\log(1/\eps)))$ samples per bidder. It runs in time polynomial in $n$, $m$ and $1/\eps$, and makes at most one demand query per sample and per arriving bidder.
\end{theorem}

Even with known distributions, no online algorithm can improve on a factor of two in general. This follows from a classic example for the prophet inequality~\citep{KS78}. For a single item, let the first bidder value it at one, and the second at $1/\delta$ with probability $\delta$ and zero otherwise. Any online algorithm obtains at most one in expectation, whereas the expected optimum is $2-\delta$.

All our mechanisms are ex post individually rational and never pay the bidders.

\paragraph{XOS bidders.}
We use submodularity only to obtain the dependence on $n$. If we do not give away any items, our mechanisms work for XOS bidders with $\log\log m$ in place of $\min\{\log\log n,\log\log m\}$. In the settings of \Cref{thm:main,thm:half}, this recovers the $O(\log\log m)$-approximation and the $(2+\eps)$-approximation with $O_\eps(\log\log m)$ samples of \citet{RS26}. In the setting of \Cref{thm:samples}, we obtain an $O(1+(\log\log m)/s)$-approximation for XOS bidders, which interpolates between the $O(\log\log m)$-approximation of \citet{RS26} with one sample and a constant approximation. We give the details at the ends of \Cref{sec:sale,sec:sample,sec:half}.

\subsection{Our Techniques}\label{sec:techniques}

A natural starting point for pricing an item is the highest value any bidder has for it in isolation. The difficulty is that a bidder who values each of a million items at one dollar may also value the entire set at just one dollar. She can make every item appear expensive, even if in an optimal allocation she receives just one of them. On the other hand, giving her a single item for free makes her marginal value for every other item zero.

\paragraph{Giving away items to learn prices.}
\citet{Qiu26} combines a random allocation of some of the items with an auction for the rest. Following this idea, we give each bidder a random set of items for free and run an auction for the remaining items. We show that the expected sum of the highest remaining marginal values is at most $3n$ times the expected welfare of the gifts. To see why, imagine moving an item from the market to a bidder's gift set. Its marginal value in the former case becomes the loss from removing it in the latter. Summed over a bidder's gifts, the removal losses are at most her value for the gifts. The factor of $O(n)$ comes from the ratio of the probabilities of leaving an item in the market and giving it to a particular bidder.

For the analysis, assign each remaining item a weight equal to its contribution to an optimal allocation of the remaining items. Suppose we could start each item's price at twice its highest marginal value. We could then stop decreasing prices after a factor of $O(n)$, since the total weight of items whose weights are still below their lowest prices would be small in expectation. This leaves $O(\log n)$ candidate prices per item.

\paragraph{Setting the starting prices.}
Asking bidders for their marginal values and then using these values to set their own prices could violate truthfulness. We use a random group of bidders to set the starting prices and exclude them from the sale. Consider an item and the bidder who receives it in the optimum, whom we call its owner. With constant probability, the group excludes the owner but includes her strongest competitor for the item. The starting price may then be arbitrarily small compared to the owner's value. This is harmless. By setting the starting price to twice the highest reported marginal value in the group, we ensure that no competitor will buy the item at this price, with a suitable rule for breaking ties at zero.

\paragraph{Learning from sales and nonsales.}
Our price search follows the framework of \citet{RS26}. For each item, they learn a distribution over prices by multiplicative weights over a sequence of rounds, each using a separate group of bidders, and then post the prices from a uniformly random round to yet another group. Their prices for all items lie in a common range whose endpoints differ by a factor polynomial in $m$. We instead search over a separate range of $O(\log n)$ prices for each item, starting from its own starting price.

We conduct a sequence of trial sales, each with a different group of bidders, and implement one of these trials uniformly at random. For each item, we update weights on its candidate prices according to whether it sold. A weighted median rule ensures that in a constant fraction of the trials run without the owner, either the item sells at a high enough price or it remains available at a low enough price. This takes only logarithmically many trials in the number of candidate prices. A sale at a high price gives us revenue. In the other case, the owner can obtain high utility if she participates in the trial we implement. This last step costs a factor equal to the number of trials.

With samples, we can give the same bidder several chances to participate. We simulate earlier trials using sample valuations and only use the actual bidders in the trial we implement. The main issue is to account for several different optimal allocations while collecting revenue on each item only once.

\paragraph{Approaching half the optimum.}
Ideally, we would price each item at half its expected contribution to the optimum. This would balance the revenue from a sale and the utility guaranteed by a nonsale. But a few samples may tell us little about this expectation, which can be driven by rare, very high values. We maintain weights on guesses for the expectation and choose a price at which the weighted average imbalance is close to zero. A sale increases the weights of guesses for which the price was too low, and a nonsale does the reverse. This gives a guarantee for every possible expectation, up to a small loss.

\subsection{Related Work}\label{sec:related}

\paragraph{Prior-free auctions.}
For submodular bidders, \citet{Dob16} obtained an $O(\sqrt{\log m})$-approximation, \citet{AS19} improved it to $O((\log\log m)^3)$, and \citet{AKS21} further improved it to $O((\log\log m)^2)$. Recently, \citet{RS26} obtained an $O(\log\log m)$-approximation for XOS bidders, both offline and in the secretary model. As discussed above, our price search builds on their framework. The use of disjoint groups of bidders to learn prices also appears in \citet{AKS21}. Our analysis relies on the comparison between revenue and utility underlying posted-price mechanisms~\citep{FGL15,RS26}. We give a self-contained proof. The new dependence on $n$ uses submodularity to control marginal values after the gifts.

\paragraph{Lower bounds.}
For XOS bidders, \citet{Agr26} showed that no universally truthful auction with polynomially many value and demand queries guarantees a constant approximation. \citet{LSX26} proved this for all universally truthful auctions with polynomial communication, and showed that the approximation ratio must grow at least as fast as $\log\log\log m$ when the number of bidders can vary. These results do not cover submodular bidders. With polynomially many value queries alone, \citet{DV15} showed that, for some constant $c>0$, no mechanism guarantees an $m^c$-approximation for submodular bidders, even under truthfulness in expectation. We also use one demand query per participating bidder. For values with polynomial bit complexity, our auction uses polynomial communication, as required for comparison with \citet{LSX26}.

\paragraph{Auctions with samples.}
\citet{DKLRS24} gave the first truthful $(2+\eps)$-approximation from samples for submodular and XOS bidders, using polynomially many samples. \citet{RS26} reduced the number of samples to $O_\eps(\log\log m)$ and also obtained an $O(\log\log m)$-approximation with one sample. \Cref{thm:samples} makes the dependence on the sample count explicit, and the sample complexity in \Cref{thm:half} is bounded in terms of $n$ alone for fixed $\eps$. We use the idea of \citet{RS26} of assigning different roles to samples and actual bidders. In the proof of \Cref{thm:half}, we also follow their approach of learning prices by multiplicative weights for each item over several rounds and then using a uniformly random round to determine the final prices. Our learning rule is different. They compute how the sale of each item in a sample profile depends on its own price, whereas we update the weights using just the outcome of one posted-price sale per sample profile.

Without the incentive requirement, \citet{DKLRS24} showed that a single sample suffices for a constant approximation for submodular and XOS bidders. \citet{CZ26} and \citet{KN26} recently showed that it suffices to obtain half the expected optimum for XOS bidders.

\section{Model}\label{sec:model}

Let $N=[n]$ be a set of bidders and $M=[m]$ be a set of indivisible items, where $n,m\ge 1$ are known. Each bidder $i\in N$ has a private valuation $v_i\colon 2^M\to\R_{\ge 0}$ that is normalized ($v_i(\emptyset)=0$) and monotone ($v_i(S)\le v_i(S')$ for $S\subseteq S'$). We write $v_i(j)$ for $v_i(\{j\})$ and $v_i(S\mid A)=v_i(A\cup S)-v_i(A)$. A valuation is \emph{submodular} if $v_i(j\mid S)\ge v_i(j\mid S')$ whenever $S\subseteq S'$ and $j\notin S'$.

An allocation $X=(X_i)_{i\in N}$ consists of pairwise disjoint subsets of $M$. Its social welfare is $\SW(X;v)=\sum_i v_i(X_i)$, and we write $\OPT(v)$ for the maximum welfare of an allocation.

\paragraph{Truthfulness.}
A bidder receiving $X_i$ at payment $\pi_i$ has utility $v_i(X_i)-\pi_i$. A deterministic mechanism is \emph{truthful} if each bidder maximizes her utility by reporting her true valuation, irrespective of the other reports. A \emph{universally truthful} mechanism draws a deterministic truthful mechanism independently of the reports. In every deterministic realization of our auctions, the bidder faces a menu independent of her report and receives an option maximizing her reported utility on that menu. Truthful reporting is therefore a dominant strategy. In the online models below, this holds for every fixed arrival order and, when applicable, every fixed realization of the advance samples.

\paragraph{Arrival models.}
In the \emph{offline} model, all bidders are present from the start. In the \emph{secretary} model, the valuation profile is fixed in advance and the bidders arrive in uniformly random order. In the \emph{prophet model with samples}, the bidders arrive in a fixed order known to the seller. The valuation of bidder $i$ is drawn from a distribution $\mathcal D_i$ that the seller does not know, independently across bidders. The seller has $s\ge 1$ samples from each $\mathcal D_i$ in advance. All samples are independent of each other and of the actual valuations. We allow the same value and demand queries to samples as to bidders, as in \citet{RS26}, and assume that the expected optimal welfare is finite. In both online models, each bidder's allocation and payment must be decided upon her arrival.

An $\alpha$-approximation obtains expected welfare at least $\OPT(v)/\alpha$ on every profile $v$. The expectation includes the arrival order in the secretary model. In the prophet model with samples, we take expectations on both sides over the valuation profile and also average the mechanism's welfare over the samples.

\paragraph{Queries.}
A value query to bidder $i$ specifies a bundle $S$ and returns $v_i(S)$. A demand query specifies nonnegative item prices $p$ and returns a bundle maximizing $v_i(S)-p(S)$, where $p(S)=\sum_{j\in S}p_j$. We fix a rule for resolving ties that depends only on the bidder, her valuation and the query. We use the same rule for a bidder and for samples from her distribution. In particular, we can use the same answers to identical queries when comparing two executions. For a posted sale of a subset of the items, we can exclude all other items by pricing each above $v_i(M)$. Running times count oracle calls and arithmetic operations. For rational answers, we also bound the bit complexity in terms of the input parameters and the bit lengths of the answers.

\paragraph{Supporting prices.}
We use the following characterization of XOS valuations.

\begin{definition}\label{def:support}
A nonnegative vector $q$ \emph{supports} a bundle $D$ under a valuation $f$ if $q(D)=f(D)$ and $q(S)\le f(S)$ for every $S\subseteq D$. A valuation is \emph{XOS} if every bundle has a supporting vector.
\end{definition}

Indeed, extending each such vector by zero outside its bundle and taking the maximum of the resulting additive valuations recovers $f$. Conversely, any nonnegative additive valuation attaining the maximum on $D$ in an XOS representation supports it. For a submodular valuation, order the items of $D$ arbitrarily and give each item its marginal value given its predecessors. These weights sum to $f(D)$ and, by diminishing marginal values, restricting the order to any subset can only increase the corresponding marginals.

Two simple consequences will be useful. First, an XOS valuation satisfies $f(S\cup\{j\})\le f(S)+f(j)$, by taking a vector supporting $S\cup\{j\}$. Second, if each item in $D$ belongs to a random set $B$ with probability at least $\beta$, then $\E f(D\cap B)\ge \beta f(D)$, by using a vector supporting $D$. Neither the mechanism nor the bidders need to compute supporting vectors.

\section{How Free Items Affect the Remaining Market}\label{sec:gifts}

Our mechanisms first give away some of the items for free and then sell the remaining items, which we call the \emph{market}.

\begin{definition}[Random gifts]\label{def:gifts}
Let $b$ be the smallest power of two at least $n$, and let $0<a\le 1/(2b)$. Independently for each item, give the item to bidder $i$ with probability $a$ for each $i\in N$, and leave it in the market with the remaining probability $\beta=1-na\ge 1/2$. Let $A_i$ be the set of items given to bidder $i$, let $B$ be the set left in the market, and let $F=\sum_i v_i(A_i)$ be the welfare of the gifts. The valuation of bidder $i$ for market items is $f_i(S)=v_i(S\mid A_i)$ for $S\subseteq B$.
\end{definition}

We use $a=1/(2b)$ until \Cref{sec:half}, where we use a smaller power of two. The use of a power of two lets us sample with a bounded number of fair coin flips. Bidders keep their gifts regardless of what happens in the subsequent auction. Each $f_i$ is normalized, monotone and submodular. If we sell the bundles $X_i\subseteq B$, the resulting welfare is exactly $F+\SW(X;f)$.

The number of prices we need to consider for each item will be determined by the following quantity. For any valuation profile $f$ on a set $B$ of market items, let
\begin{equation}\label{eq:highest}
 u_j(f)=\max_{i\in N} f_i(j)
 \qquad\text{and}\qquad
 U(f)=\sum_{j\in B}u_j(f).
\end{equation}
We always have $U(f)\le |B|\cdot\OPT(f)$, since giving a single item to a bidder who values it most is feasible. This is tight even for one bidder who values every nonempty bundle at one. The gifts allow us to obtain a bound in terms of $n$ instead.

\begin{lemma}\label{lem:gift}
For every submodular valuation profile $v$, the random gifts with $a=1/(2b)$ satisfy
\[
 \E[F+\OPT(f)]\ge \tfrac12\OPT(v)
 \qquad\text{and}\qquad
 \E U(f)\le (2b-n)\E F\le 3n\E F.
\]
Consequently, for $d=\min\{n,m\}$ we have $\E U(f)\le 3d\,\OPT(v)$.
\end{lemma}

\begin{proof}
Fix an optimal allocation $O$ for $v$. Allocating $O_i\cap B$ to bidder $i$ in addition to her gifts shows that
\[
 F+\OPT(f)\ge \sum_i v_i(A_i\cup(O_i\cap B))\ge\sum_i v_i(O_i\cap B).
\]
Each item is in $B$ with probability $\beta\ge 1/2$, giving the first claim.

For the second claim, fix a bidder $i$ and an item $j$. Condition on the placements of all items other than $j$, so $A_i\setminus\{j\}$ is fixed. If $j$ stays in the market, its value to $i$ is $v_i(j\mid A_i\setminus\{j\})$. If $j$ is given to $i$, the loss from removing it from her gifts is exactly the same quantity. The probabilities of the two events are $\beta$ and $a$, respectively. Summing over $j$ gives
\begin{align*}
 \E\sum_{j\in B} f_i(j)
 &=\frac{\beta}{a}\,\E\sum_{j\in A_i}\bigl(v_i(A_i)-v_i(A_i\setminus\{j\})\bigr)\\
 &\le (2b-n)\E v_i(A_i).
\end{align*}
To see the inequality, order $A_i$ arbitrarily. By submodularity, the loss from removing any one item is at most its marginal value given just its predecessors. These marginals sum to $v_i(A_i)$. Summing over $i$ and bounding each maximum by a sum proves the second claim.

Finally, the gifts form a feasible allocation, so $F\le\OPT(v)$. Also $f_i(j)\le v_i(j)\le\OPT(v)$ for every $i$ and $j\in B$, giving $U(f)\le m\OPT(v)$. Combining these two bounds gives the stated dependence on $d$.
\end{proof}

\section{A Truthful Auction for the Remaining Items}\label{sec:sale}

We now fix an arbitrary XOS valuation profile $f$ on $B$. The auction in this section can be run on its own or after the gifts of \Cref{def:gifts}. We will bound its approximation loss in terms of $U(f)$. The auction does not need to know $U(f)$ or $\OPT(f)$.

We cannot use the mechanism of \citet{RS26} as a black box here. Its prices for all items lie in a common range, which is set by the highest value for the entire set of items among an initial group of bidders. To benefit from a bound on $U(f)$, which sums the highest values for the individual items, we need a separate range for each item.

\begin{lemma}\label{lem:sale}
Let $K\ge 1$ and $T\ge 8\log(K+1)$ be integers, with $T$ a power of two. There is a universally truthful auction for XOS bidders with expected welfare at least
\[
 \frac{1}{128T}\left(\OPT(f)-\frac{4}{2^K}U(f)\right).
\]
It makes at most one demand query and $O(|B|+1)$ value queries per bidder, runs in time polynomial in $n,|B|,K,T$, and works in both the offline and secretary models.
\end{lemma}

The two terms in the guarantee explain how we will choose the parameters. Each item will have $K+1$ candidate prices spanning a factor of $2^K$. Increasing $K$ reduces the welfare we may lose on items that are priced too high, at the cost of a logarithmic increase in the number of trials $T$.

\subsection{The Mechanism}\label{sec:mechanism}

\Cref{alg:sale} describes the auction. The order of the bidders is fixed independently of their reports and of all the random choices in the algorithm, and we use its restriction to each group when conducting a sale. Each bidder has exactly one role. She is a price setter, is inactive, or joins one of the trials.

\begin{algorithm}[t]
\caption{Auction for the market items}\label{alg:sale}
\begin{algorithmic}[1]
\Require Market items $B$, bidders with XOS valuations $f_i$ on $B$, an order of the bidders, integers $K$ and $T$ as in \Cref{lem:sale}
\Statex \textbf{Stage 1: Assign roles}
\State Independently place each bidder in the set $N_0$ of \emph{price setters} with probability $1/2$.
\State Independently for each bidder outside $N_0$, let her remain inactive with probability $1/2$ and join trial $t$ with probability $1/(2T)$ for each $t\in[T]$.
\State Independently select a trial $\tau$ uniformly from $[T]$ to implement.
\Statex \textbf{Stage 2: Set candidate prices}
\State For each item $j\in B$, let $c_j=\max_{i\in N_0} f_i(j)$, where the maximum of the empty set is zero.
\State If $c_j>0$, let the candidate prices for $j$ be $P_j=\{2c_j\,2^{-k}:k=0,\ldots,K\}$, and give each a mass of one.
\State If $c_j=0$, post price zero for $j$ in every trial.
\Statex \textbf{Stage 3: Conduct the trials}
\For{$t=1,\ldots,T$}
\State Start with a fresh copy of $B$. For each item $j$ with $c_j>0$, post the smallest weighted median $p_{tj}$ of $P_j$.
\State Visit the bidders in trial $t$ in order. Each takes a utility-maximizing bundle from the remaining items at the posted prices and deletes from it every item $j$ with $p_{tj}=f_i(j)=0$, where $i$ is the bidder.
\State For each item $j$ with $c_j>0$, if $j$ sold, halve the mass at every candidate price weakly \emph{below} $p_{tj}$. Otherwise, halve the mass at every candidate price weakly \emph{above} $p_{tj}$.
\EndFor
\Statex \textbf{Stage 4: Implement trial $\tau$}
\State The bidders in trial $\tau$ receive the items they kept and pay the sum of the posted prices for them. All other bidders receive no market items and pay zero.
\end{algorithmic}
\end{algorithm}

\paragraph{Weighted medians.}
A \emph{weighted median} of $P_j$ is a candidate price such that the candidates weakly below it and those weakly above it each carry at least half the total mass on $P_j$. We keep all the candidates throughout, so we can return to a price even after moving away from it.

\paragraph{The deletion rule.}
Deleting an item $j$ with $p_{tj}=f_i(j)=0$ preserves the utility of bidder $i$, since an item of zero singleton value has zero marginal value for an XOS bidder. Only the items she keeps are removed from the supply of the trial.

\paragraph{Truthfulness and running time.}
Everyone keeps any gifts they were given. We can stop as soon as we have conducted trial $\tau$. Fix all the random choices. A bidder outside trial $\tau$ has no influence on her own outcome. A bidder in trial $\tau$ has no influence on the prices she faces or on the items still available at her turn. She can purchase any subset of those items and pays the sum of the posted prices. Truthful reporting gives her a utility-maximizing option, so the auction is universally truthful. Buying nothing is an option, and all prices are nonnegative.

In the presence of gifts, one demand query to $v_i$ suffices to implement a demand query to $f_i$. Price the items in $A_i$ at zero, quote the posted prices on the available items, and price all other items above $v_i(M)$. Adding any omitted gifts to the returned bundle cannot decrease its value. The market part of the resulting bundle therefore maximizes utility under $f_i$. The exclusion prices are only used to implement the query. The menu on the available items is independent of the bidder's report.

We can obtain all needed singleton values under $f_i$ with one query for $A_i$ and one for each $A_i\cup\{j\}$, $j\in B$. Each bidder takes part in at most one trial. The candidate prices are dyadic multiples of reported values and the masses are powers of two with exponents between $-T$ and zero. Thus the auction has the claimed running time, including polynomial bit complexity for rational answers.

\subsection{Useful Trials}\label{sec:help}

Fix an optimal allocation for $f$. For each item $j$ in this allocation, call the bidder receiving it its \emph{owner} and let $q_j$ be its weight in a vector supporting her bundle. Set $q_j=0$ for unallocated items. We have $\sum_j q_j=\OPT(f)$. It suffices to account for the items in
\[
 J=\{j\in B:q_j>0\text{ and }q_j\ge 4u_j(f)/2^K\},
\]
since the total weight outside $J$ is at most $4U(f)/2^K$.

Fix $j\in J$ and let $i$ be its owner. We would like to price $j$ low enough for $i$ to obtain substantial utility if the item remains available to her, and high enough for the auction to collect substantial revenue if someone else buys it. To analyze how often one of these events occurs, we first run the trials \emph{without} $i$.

\begin{definition}[Useful trials]\label{def:useful}
A trial is \emph{useful} for $j$ if either $j$ sells at a price of at least $q_j/4$ or it remains unsold at a price of at most $q_j/2$.
\end{definition}

Among the bidders other than $i$, fix one with highest singleton value for $j$, breaking ties by index. Let $E_j$ be the event that $i$ is outside $N_0$ and this competitor is in $N_0$. If there is no other bidder, require only that $i$ be outside $N_0$. In either case, $\Pr(E_j)\ge 1/4$.

\begin{lemma}\label{lem:median}
Fix the set $N_0$ of price setters so that $E_j$ holds. With $i$ inactive, at least $T/4$ of the $T$ trials are useful for $j$, for any assignment of the other bidders to the trials.
\end{lemma}

\begin{proof}
Every competitor has singleton value at most $c_j$ for the item. If $c_j=0$, the deletion rule ensures that $j$ is never sold and every trial is useful. Otherwise, let $z$ be the largest candidate price at most $q_j/2$. Such a price exists since the lowest candidate is $2c_j/2^K\le 2u_j(f)/2^K\le q_j/2$.

We claim that every trial that halves the mass at $z$ is useful. If $j$ remains unsold in such a trial, its posted price is at most $z\le q_j/2$. If it sells, the price is at least $z$. When $q_j\le 4c_j$, the geometric spacing of the candidates gives $z>q_j/4$, as desired.

The remaining case is precisely the one in which the owner's weight is too large for the grid. If $q_j>4c_j$, then $z=2c_j$ is the highest candidate. A sale that halves its mass would have to occur at price $2c_j$. Every competitor would strictly benefit from dropping $j$ at that price, since dropping it costs her at most $c_j$ in value. Hence such a sale is impossible.

Each trial halves at least half the total mass. If the mass at $z$ was halved $h$ times, its final mass cannot exceed the final total mass, so
\[
 2^{-h}\le (K+1)(3/4)^T.
\]
It follows that $h\ge T\log(4/3)-\log(K+1)\ge T/4$, as $T\ge 8\log(K+1)$.
\end{proof}

The proof only uses a bound on the singleton values of the bidders who can participate in each trial. In particular, the set of participants in a trial can be empty.

\subsection{Accounting for the Implemented Trial}\label{sec:accounting}

The useful trials for different items were identified in different executions of the auction, each missing one owner. We next show how to account for all these items in a single feasible outcome.

\begin{proof}[Proof of \Cref{lem:sale}]
Fix $j\in J$ with owner $i$. Condition on $N_0$ satisfying $E_j$ and fix all roles except the role of $i$ outside $N_0$. Leave $\tau$ random. Run all trials with $i$ inactive, including the ones that would be skipped if we stopped after trial $\tau$. Let $H$ and $L$ count the useful sales and useful nonsales of $j$, respectively. By \Cref{lem:median}, $H+L\ge T/4$.

Now restore $i$'s random role. We charge welfare to $j$ on two disjoint events.
\begin{itemize}
 \item If $i$ is inactive and $\tau$ is one of the $H$ trials, charge $q_j/4$ to the revenue from selling $j$. This happens with probability $H/(2T)$. The sale occurs exactly as in the execution without $i$.
 \item If $i$ joins trial $\tau$ and $\tau$ is one of the $L$ trials, charge $q_j/2$ to $i$'s utility. This happens with probability $L/(2T^2)$. Inserting $i$ into this trial changes neither the earlier trials nor the choices of bidders preceding her in this trial. Thus $j$ is available at her turn at a price of at most $q_j/2$.
\end{itemize}
The conditional expected charge is at least
\[
 \frac{q_j H}{8T}+\frac{q_j L}{4T^2}
 \ \ge\ \frac{q_j(H+L)}{8T^2}
 \ \ge\ \frac{q_j}{32T}.
\]
We make no charge when $E_j$ fails. Since $\Pr(E_j)\ge 1/4$, the expected charge on $j$ is at least $q_j/(128T)$.

To sum these charges, fix the actual outcome, including all roles and the selected trial. Each sold item is charged to revenue at most once, and by at most its price. For any bidder $i$, let $C_i$ be the set of items charged to her utility. Every item in $C_i$ belongs to her optimal bundle, is available at her turn, and costs at most half its weight. She could buy all of $C_i$ together, so her actual utility is at least
\[
 f_i(C_i)-\sum_{j\in C_i}p_{\tau j}\ge \frac12\sum_{j\in C_i} q_j.
\]
The total charge is therefore at most the sum of revenue and utilities, which equals the welfare of the implemented trial under $f$. Taking expectations and summing over $J$ gives the desired welfare bound.

For the secretary model, draw the group sizes before any arrivals by taking the counts of $n$ independent role draws. Use consecutive blocks of the random arrival order for the price setters, trials $1,\ldots,T$, and inactive bidders, in that order. Conditional on the counts, the resulting partition is uniform over partitions of those sizes, just as for independent roles. Within the groups the orders are uniform and independent, exactly as if we had first drawn an independent uniform priority order and then restricted it to each group. The preceding analysis holds for every fixed priority order. All information needed to post prices is available at the start of each trial, and we can finalize each bidder's allocation and payment at her turn.
\end{proof}

\subsection{Proof of the Main Theorem}\label{sec:main}

\begin{proof}[Proof of \Cref{thm:main}]
Set $d=\min\{n,m\}$, $K=\ceil{\log(48d)}$, and let $T$ be the smallest power of two at least $8\log(K+1)$. Make the gifts of \Cref{def:gifts} with $a=1/(2b)$ and run the auction of \Cref{lem:sale} on the resulting market. Conditional on the gifts, the lemma applies to the fixed profile $f$ of marginal valuations. Thus
\begin{align*}
 \E[\SW]
 &\ge \E F+\frac{1}{128T}\left(\E\OPT(f)-\frac{4}{2^K}\E U(f)\right)\\
 &\ge \E F+\frac{1}{128T}\left(\frac{\OPT(v)}{2}-\E F-\frac{12d}{2^K}\OPT(v)\right)\\
 &\ge \frac{\OPT(v)}{512T},
\end{align*}
where the second inequality follows from \Cref{lem:gift}. Since $T=O(\log\log d)$, this proves the guarantee. We can compute $T$ by testing $2^T\ge (K+1)^8$ for successive powers of two. All random choices use a polynomial number of fair coin flips in the worst case.

For random arrivals, draw the gifts for the $n$ arrival positions in advance and reserve them immediately. Give each bidder the gifts for her position upon arrival. For any fixed permutation, the induced distribution of gifts to bidders is the same, by symmetry. Hence the gifts are independent of the permutation and of the role counts. Conditional on the gifts to the bidders, the arrival order is still uniform, as needed for \Cref{lem:sale}. The gifts are independent of all reports and require no queries, so the incentive and query guarantees carry over.
\end{proof}

\paragraph{XOS valuations.}
If we omit the gifts and apply \Cref{lem:sale} directly with $K=\ceil{\log(8m)}$, we have $4U(v)/2^K\le\OPT(v)/2$. Taking $T$ as above recovers the $O(\log\log m)$-approximation of \citet{RS26} for XOS bidders. The argument for $O(\log\log n)$ uses diminishing returns. In particular, contracting an XOS valuation by a gift set need not preserve the XOS property. For instance, take the maximum of an additive valuation worth one for item $a$ alone and an additive valuation worth one for each of $b$ and $c$. After receiving $a$, the bidder values each of $b$ and $c$ at zero on its own, but values the pair at one.

\section{A Tradeoff Between Samples and Approximation}\label{sec:sample}

We now consider the prophet model with $s\ge 1$ samples per bidder.

We first analyze a deterministic collection of $s$ valuation profiles. The main observation is that we may compare the welfare of one trial to the \emph{sum} of the optimal welfares of all $s$ profiles. To do so, we must ensure that only one valuation per bidder is used in that trial.

\subsection{Accounting for Several Profiles}\label{sec:several}

Fix $s$ XOS profiles $f^1,\ldots,f^s$ on the same market $B$. Treat each pair $(i,r)$ with $i\in N$ and $r\in[s]$ as a separate bidder with valuation $f_i^r$. We call $(i,r)$ a copy of $i$. Use \Cref{alg:sale} with independent roles for all $ns$ copies and the following modification.

\begin{quote}
If several copies of the same bidder join the same trial, retain only the one with the smallest index $r$. Visit the retained copies in the given order of the original bidders.
\end{quote}

All copies in $N_0$ contribute to the initial prices. Let $Z$ denote the welfare of the implemented trial, evaluating each purchase using the valuation of the retained copy making it.

\begin{lemma}\label{lem:copies}
For any integer $K\ge 1$ and any power of two $T$ with $T\ge 8\max\{s,\log(K+1)\}$, the modified experiment satisfies
\[
 \E Z\ge \frac{1}{128T}
 \left(\sum_{r=1}^{s}\OPT(f^r)-\frac{4s}{2^K}\sum_{r=1}^{s}U(f^r)\right).
\]
\end{lemma}

\begin{proof}
Fix an optimal allocation and supporting weights $q_j^r$ for each profile $f^r$. Let $u_j^*=\max_{i,r} f_i^r(j)$. Consider the pairs $(j,r)$ with $q_j^r>0$ and $q_j^r\ge 4u_j^*/2^K$. The total weight excluded is at most
\[
 \frac{4s}{2^K}\sum_{j\in B}u_j^*\le \frac{4s}{2^K}\sum_{r=1}^s U(f^r).
\]

Fix one of the remaining pairs and let $i$ be the owner of $j$ in profile $r$. The owner copy is $(i,r)$. As before, condition on the owner copy being outside $N_0$ and a highest-valued competitor for $j$ among \emph{all other copies} being in it, if another copy exists. This event has probability at least $1/4$. Fix all remaining roles except that of the owner copy, which we first make inactive. The proof of \Cref{lem:median} applies unchanged to the retained participants. There are at least $T/4$ useful trials for weight $q_j^r$.

Discard from consideration all trials joined by any other copy of $i$. This excludes at most $s-1$ trials. Among the remaining useful trials, write $H$ for the number of sales and $L$ for the number of nonsales. Then
\[
 H+L\ge T/4-(s-1)\ge T/8.
\]
If the owner copy joins one of these trials, it will be retained and will displace no one.

Restore its random role. On the same two events as in \Cref{sec:accounting}, charge $q_j^r/(4s)$ to revenue for a useful sale, or $q_j^r/2$ to the owner copy's utility for a useful nonsale. The conditional expected charge is at least
\[
 \frac{q_j^r H}{8sT}+\frac{q_j^r L}{4T^2}
 \ \ge\ \frac{q_j^r(H+L)}{4T^2}
 \ \ge\ \frac{q_j^r}{32T},
\]
using $T\ge 2s$ in the first inequality. Accounting for the conditioning event gives an expected charge of at least $q_j^r/(128T)$.

An item can now be charged to revenue in up to $s$ profiles, but each charge is at most $1/s$ of its actual price. Only the retained copy of each bidder can receive utility charges. All such charges to that bidder come from the same profile and are covered by buying the corresponding subset of her optimal bundle in that profile. Hence the total charge is at most $Z$ pointwise. Summing over the pairs proves the lemma.
\end{proof}

\subsection{Using the Actual Bidders in One Trial}\label{sec:samples-mechanism}

Let $d=\min\{n,m\}$. \Cref{alg:samples} describes the mechanism for \Cref{thm:samples}. It uses $K=\ceil{\log(48sd)}$ and the smallest power of two $T$ that is at least $8\max\{s,\log(K+1)\}$.

\begin{algorithm}[t]
\caption{Auction with $s$ samples per bidder}\label{alg:samples}
\begin{algorithmic}[1]
\Require Arrival order of the bidders, $s$ samples from each $\mathcal D_i$, integers $K$ and $T$
\Statex \textbf{Stage 1: Make all random choices}
\State Draw the gifts $(A_i)_{i\in N}$ and the market $B$ of \Cref{def:gifts} with $a=1/(2b)$.
\State Assign independent roles to the copies $(i,r)$ with $i\in N$ and $r\in[s]$, and select the trial $\tau$, as in Stage~1 of \Cref{alg:sale}.
\State In each trial, retain only the copy with the smallest index $r$ among the copies of each bidder.
\Statex \textbf{Stage 2: Set the prices using samples}
\State Let the valuation of each copy $(i,r)$ on $B$ be the marginal valuation of the $r$th sample from $\mathcal D_i$ given $A_i$.
\State Set the candidate prices as in Stage~2 of \Cref{alg:sale}, using all the copies in $N_0$.
\State Conduct trials $1,\ldots,\tau-1$ as in Stage~3 of \Cref{alg:sale}, visiting the retained copies in the arrival order.
\State Compute the prices $p_{\tau j}$ for trial $\tau$.
\Statex \textbf{Stage 3: Sell to the arriving bidders}
\State When bidder $i$ arrives, give her $A_i$. If a copy of $i$ is retained in trial $\tau$, also sell her a utility-maximizing bundle from the remaining market items at the prices $p_{\tau j}$, subject to the deletion rule.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:samples}]
All the choices in Stage~1 precede any queries. The seller can compute the candidate prices and simulate every trial preceding $\tau$ using only the samples. Thus the prices for trial $\tau$ are fixed before anyone arrives. Stage~3 implements precisely this trial, since it uses the given arrival order, with the actual valuation of bidder $i$ in place of the sample for her retained copy. Fixing all samples and random choices, each bidder's menu is independent of her actual report. This proves universal truthfulness, individual rationality and the payment guarantee. Each copy uses at most one demand query, and at most one copy of each bidder uses her actual valuation.

\paragraph{Distribution of the simulated profiles.}
Let $v^r_i$ denote the valuation used for copy $(i,r)$, that is, the actual valuation of bidder $i$ if the copy is retained in trial $\tau$ and the $r$th sample from $\mathcal D_i$ otherwise. Conditional on the roles, $\tau$, and the gifts, the $ns$ entries of this array are independent and each $v_i^r$ has law $\mathcal D_i$. Indeed, we replace at most one sample per bidder by a fresh independent draw from the same distribution. The conditional law does not depend on the roles, $\tau$, or the gifts. Consequently, we may equivalently draw the entire array first, give each copy of $i$ the same gifts $A_i$, and apply \Cref{lem:copies} to the resulting profiles $f^r_i(\cdot)=v_i^r(\cdot\mid A_i)$ on $B$.

Let $W$ denote the expected optimum on the actual profile and $G$ the expected welfare from the gifts alone. For each $r$, \Cref{lem:gift} implies
\[
 \E\OPT(f^r)\ge W/2-G
 \qquad\text{and}\qquad
 \E U(f^r)\le 3dW.
\]
The implemented trial contributes $Z$ in addition to the actual bidders' gifts. Counting the gifts only once and taking expectations in \Cref{lem:copies} gives
\begin{align*}
 \E[\SW]
 &\ge G+\frac{s}{128T}\left(W/2-G-\frac{12sd}{2^K}W\right)\\
 &\ge G+\frac{s}{128T}(W/4-G)
 \ \ge\ \frac{s}{512T}W.
\end{align*}
Since $T=O(s+\log\log d)$, the approximation factor is $O(1+(\log\log d)/s)$, as claimed. The procedure is polynomial in $n,m,s$ and the bit lengths of the query answers.
\end{proof}

\paragraph{XOS valuations.}
The same argument for XOS valuations, omitting gifts and taking $K=\ceil{\log(8sm)}$, gives an $O(1+(\log\log m)/s)$-approximation. Indeed, $U(f^r)\le m\OPT(f^r)$ for every profile, so at most half the sum of the optima is lost in \Cref{lem:copies}.

\section{Approaching Half the Expected Optimum}\label{sec:half}

To prove \Cref{thm:half}, we give away items with a smaller probability and learn prices for the rest. In each training round we run a sale on a fresh sample profile and use the sale outcomes to choose the next price vector. We select one round uniformly at random and offer its prices to the actual bidders in the same order.

\subsection{A Welfare Bound for Posted Prices}

Fix the gifts and consider the resulting independent valuations $f_i$ on $B$. The analysis of the price update works for arbitrary XOS valuations. For each profile, fix an optimal allocation and supporting weights for the bidders' optimal bundles, setting the weights of unallocated items to zero. Let $\mu_j$ be the expected weight of item $j$, so $\sum_{j\in B}\mu_j=\E\OPT(f)$. The seller does not know these numbers.

For a fixed price vector $p$, run a sequential posted-price sale in the given order, using the deletion rule from \Cref{sec:mechanism} for zero-priced items. Write $y_j(p)$ for the probability that item $j$ sells. We use the following welfare bound from the posted-price analysis of \citet{FGL15} and \citet{RS26}, and include its proof for completeness. Write $z_+=\max\{z,0\}$.

\begin{lemma}\label{lem:certificate}
The expected welfare of the sale is at least
\[
 \sum_{j\in B}\bigl(p_j y_j(p)+(\mu_j-p_j)_+(1-y_j(p))\bigr).
\]
\end{lemma}

\begin{proof}
The first terms give the expected revenue. To bound utility, for each bidder $i$ form a profile consisting of her own valuation and fresh independent draws for all other bidders. Let $O_i$ and $q_{ij}$ be her optimal bundle and its supporting weights in this profile. Both are independent of the set of items available at her turn, which depends only on earlier bidders.

Bidder $i$ could buy every available $j\in O_i$ with $q_{ij}>p_j$. Each item is available with probability at least $1-y_j(p)$. Thus the sum of expected utilities is at least
\[
 \sum_{j\in B}(1-y_j(p))
 \sum_i \E\bigl[\mathbf{1}_{\{j\in O_i\}}(q_{ij}-p_j)_+\bigr].
\]
Each resampled profile has the original distribution. Hence $\sum_i\Pr[j\in O_i]\le 1$ and $\sum_i\E[\mathbf{1}_{\{j\in O_i\}}q_{ij}]=\mu_j$. The inner sum is nonnegative and at least $\mu_j-p_j$, as required.
\end{proof}

For a guess $x>0$ for the expected weight of an item, define
\[
 g_x(p)=2\min\{p/x,1\}-1,\qquad g_\infty(p)=-1.
\]
For any $\mu>0$, price $p\ge 0$, and sale probability $y$, we have
\begin{equation}\label{eq:score}
 py+(\mu-p)_+(1-y)\ \ge\ \frac{\mu}{2}\bigl(1+g_\mu(p)(2y-1)\bigr).
\end{equation}
Indeed, we have equality for $p\le\mu$, and for $p>\mu$ the right-hand side is $\mu y$. This is an unperturbed version of an inequality of \citet{RS26}.

If we knew $\mu_j$, we could simply post $p_j=\mu_j/2$, making $g_{\mu_j}(p_j)=0$. Our idea is to make a weighted average of $g_x(p_j)$ over guesses $x$ equal to zero, up to rounding. We then adjust the weights to protect each individual guess.

\subsection{Choosing Prices from Sale Outcomes}\label{sec:update}

Fix an accuracy parameter $\gamma$ that is a power of two in $(0,1/2]$ and an integer $\Lambda\ge 2$. Each item has its own upper price $R$ and lower scale $\ell=R/\Lambda$. We specify how to choose $R$ below. For now, consider one item with $R>0$. There is a weight $w_x$, initially one, for each guess in
\[
 \mathcal X=\{\ell(1+\gamma)^k: k=0,\ldots,h\}\cup\{\infty\},
 \qquad h=\min\{k\in\mathbb Z_{\ge 0}:(1+\gamma)^k\ge\Lambda\}.
\]
The number $|\mathcal X|=h+2$ of guesses is common to all items with positive upper prices.

In each round, choose the price of this item before seeing the new sample profile. Let
\[
 \bar g(p)=\frac{\sum_{x\in\mathcal X}w_xg_x(p)}{\sum_{x\in\mathcal X}w_x}.
\]
Post the smallest multiple of $\gamma\ell/2$ in $[0,R]$ with $\bar g(p)\ge 0$. If there is no such multiple, post $R$. After the sale, let $Y$ be one if the item sold and zero otherwise. Update each weight by
\begin{equation}\label{eq:update}
 w_x\ \gets\ w_x\bigl(1-\gamma g_x(p)(2Y-1)\bigr).
\end{equation}
For an item with $R=0$, always post zero.

\begin{lemma}\label{lem:learn}
Suppose that at price $R>0$ the item sells with probability at most $1/2$, regardless of the other prices. Run the update for $T\ge \gamma^{-2}\log|\mathcal X|$ rounds on fresh independent profiles. Denote the item's price and sale indicator in round $t$ by $p_t$ and $Y_t$. For every $\mu\ge\ell$,
\[
 \frac{1}{T}\sum_{t=1}^T\E\bigl[g_\mu(p_t)(2Y_t-1)\bigr]\ge -5\gamma.
\]
\end{lemma}

\begin{proof}
Condition on the history up to the start of a round. All prices are now fixed. If $\bar g$ reaches zero, the chosen price satisfies $0\le\bar g(p_t)\le\gamma$. Indeed, $\bar g(0)=-1$, the slope is at most $2/\ell$, and $R$ is a grid point. Otherwise we post $R$, where both $\bar g(R)$ and the conditional expectation of $2Y_t-1$ are nonpositive. In either case,
\[
 \E[\bar g(p_t)(2Y_t-1)\mid\text{history}]\ge-\gamma.
\]
Thus the expected total weight after the update is at most $1+\gamma^2$ times the previous total. Writing $V$ for the final total weight and $\ln$ for the natural logarithm, we obtain
\[
 \E\ln V\le\ln\E V\le\ln|\mathcal X|+\gamma^2T.
\]
On the other hand, for each $x\in\mathcal X$, the final weight $w_x$ satisfies
\[
 \ln V\ge \ln w_x
 \ge -\gamma\sum_{t=1}^T g_x(p_t)(2Y_t-1)-\gamma^2T,
\]
by $\ln(1-z)\ge-z-z^2$ for $|z|\le 1/2$. Combining the two bounds gives an average expected score of at least $-2\gamma-(\ln|\mathcal X|)/(\gamma T)\ge-3\gamma$ for every guess.

Let $x_{\max}$ be the largest finite guess. If $\ell\le\mu\le x_{\max}$, rounding $\mu$ down to the nearest guess changes $g_\mu(p)$ by at most $2\gamma$ at every price. For $\mu>x_{\max}$, all posted prices are at most $R\le x_{\max}$, so
\[
 g_\mu(p)=\frac{x_{\max}}{\mu}g_{x_{\max}}(p)+
 \left(1-\frac{x_{\max}}{\mu}\right)g_\infty(p).
\]
The same lower bound for the two guesses applies to their convex combination. This proves the claim even when $\mu$ is arbitrarily large compared to all the prices we have seen.
\end{proof}

\subsection{Setting the Price Ranges}\label{sec:half-mechanism}

Choose $\gamma=2^{-\kappa}$ with $\kappa$ a positive integer such that $\eps/64<\gamma\le\eps/32$. As before, let $d=\min\{n,m\}$ and let $b$ be the smallest power of two at least $n$. \Cref{alg:half} describes the mechanism for \Cref{thm:half}. It uses $\kappa$ samples per bidder to set the upper prices and $T$ samples per bidder to learn the prices, where
\[
 \Lambda=\frac{4\kappa d}{\gamma^2}
 \qquad\text{and}\qquad
 T\text{ is the smallest power of two at least }\gamma^{-2}\ceil{\log|\mathcal X|}.
\]

\begin{algorithm}[t]
\caption{A $(2+\eps)$-approximation from samples}\label{alg:half}
\begin{algorithmic}[1]
\Require Arrival order of the bidders, $\kappa+T$ samples from each $\mathcal D_i$
\Statex \textbf{Stage 1: Give away items}
\State Draw the gifts $(A_i)_{i\in N}$ and the market $B$ of \Cref{def:gifts} with $a=\gamma/b$.
\Statex \textbf{Stage 2: Set the price ranges}
\State Let $f^1,\ldots,f^\kappa$ be the profiles of marginal valuations given the gifts in the first $\kappa$ samples.
\State For each item $j\in B$, set $R_j=2\max_{k\in[\kappa]}u_j(f^k)$ and $\ell_j=R_j/\Lambda$.
\Statex \textbf{Stage 3: Learn prices}
\For{$t=1,\ldots,T$}
\State For each item $j\in B$, choose a price $p_{tj}\in[0,R_j]$ by the rule in \Cref{sec:update}.
\State Conduct a sale at the prices $(p_{tj})_{j\in B}$ to the marginal valuations in a fresh sample profile, visiting the bidders in the arrival order and using the deletion rule.
\State For each item $j\in B$ with $R_j>0$, update its weights by \eqref{eq:update}.
\EndFor
\Statex \textbf{Stage 4: Sell to the arriving bidders}
\State Choose a round $t^*$ uniformly from $[T]$. When bidder $i$ arrives, give her $A_i$ and sell her a utility-maximizing bundle from the remaining market items at the prices $(p_{t^*j})_{j\in B}$, subject to the deletion rule.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:half}]
Writing $W=\E\OPT(v)$ and $G=\E F$, we get
\begin{equation}\label{eq:smallgifts}
 G+\E\OPT(f)\ge (1-\gamma)W,\qquad
 \E U(f)\le \frac{2d}{\gamma}W.
\end{equation}
Indeed, each item remains in the market with probability $\beta=1-na\ge 1-\gamma$. In the proof of \Cref{lem:gift} the ratio $\beta/a$ is now at most $2n/\gamma$, and we still have $U(f)\le m\OPT(v)$.

Fix the gifts. For each $j\in B$ separately, with probability at least $1-2^{-\kappa}=1-\gamma$ over the first $\kappa$ samples, we have
\begin{equation}\label{eq:cap}
 \Pr_f[u_j(f)>R_j/2]\le 1/2.
\end{equation}
In fact, it suffices that at least one of the $\kappa$ observations is at least a median of $u_j(f)$. Whenever \eqref{eq:cap} holds, the probability of selling $j$ at $R_j$ is at most $1/2$ for every vector of other prices. If $R_j>0$, no bidder buys it when $u_j(f)\le R_j/2$, by the XOS singleton bound. If $R_j=0$, the deletion rule gives the same conclusion.

Fix the first $\kappa$ samples. Conditional on the history before any training round $t$, the probability that item $j$ sells in that round is $y_j(p_t)$, where $p_t$ denotes the full price vector. The same is true if we offer $p_t$ to the real bidders, since their valuations are independent of all the samples. Thus the expected contribution of $j$ to the bound in \Cref{lem:certificate} for the real sale is the average of its expected contributions in the training rounds.

Suppose \eqref{eq:cap} holds for $j$. If $\mu_j\ge\ell_j>0$, then \eqref{eq:score} and \Cref{lem:learn} give a contribution of at least $(1-5\gamma)\mu_j/2$. If $R_j=0$, the contribution is at least $\mu_j/2$ directly. For $\mu_j<\ell_j$, we use nonnegativity. Thus, whenever \eqref{eq:cap} holds, the contribution is at least
\[
 (1-5\gamma)\mu_j/2-\ell_j/2.
\]
Since $\mu_j$ is fixed given the gifts, we can average over the first $\kappa$ samples for each item separately. We lose at most $\gamma\mu_j/2$ from the failure of \eqref{eq:cap}. No simultaneous guarantee over all items is needed.

Finally, averaging also over the gifts, the sum of the lower scales satisfies
\[
 \E\sum_{j\in B}\ell_j
 \le \frac{2\kappa}{\Lambda}\E U(f)
 \le \gamma W.
\]
Adding the welfare of the gifts and applying \eqref{eq:smallgifts}, we obtain
\begin{align*}
 \E[\SW]
 &\ge G+\frac{1-6\gamma}{2}\E\OPT(f)-\frac{\gamma}{2}W\\
 &\ge G+\frac{1-6\gamma}{2}\bigl((1-\gamma)W-G\bigr)-\frac{\gamma}{2}W\\
 &\ge (1/2-4\gamma)W\ge W/(2+\eps).
\end{align*}

All prices and gifts are fixed before any actual bidder arrives. The same menu argument as in \Cref{sec:mechanism} gives universal truthfulness and the query bound. The first $\kappa$ sample profiles use only value queries. Since $|\mathcal X|=O(\gamma^{-1}\log\Lambda)$, the sample count $\kappa+T$ is $O(\eps^{-2}(\log\log d+\log(1/\eps)))$, as claimed. There are $2\Lambda/\gamma+1$ possible prices for an item with $R_j>0$. Each price and finite guess is a rational multiple of $R_j$ of polynomial bit length. Hence each update factor, and thus any product of $T$ factors, has polynomial bit length.
\end{proof}

\paragraph{XOS valuations.}
Omitting the gifts and taking $d=m$ recovers the $(2+\eps)$-approximation of \citet{RS26} for XOS bidders, with one simulated sale per training profile.

\FloatBarrier
\section{Open Questions}\label{sec:open}

The $O(\log\log n)$ factor in \Cref{thm:main} is lost on items that frequently remain unsold at a low price. Their owners benefit from these prices only if they participate in the trial we implement. In \Cref{thm:samples}, we give a bidder several chances to participate by simulating all her earlier appearances using independent samples. Doing this with her own valuation instead would let her influence the prices she faces. Giving the owner access to low prices from several trials while preserving truthfulness and feasibility could help answer the following question of \citet{LSX26}.

\Needspace{4\baselineskip}
\begin{open}
Is there a universally truthful mechanism using polynomial communication that achieves a constant approximation to the optimal social welfare for submodular bidders, independently of both the number of bidders and the number of items?
\end{open}

\begingroup
\small
\setlength{\bibsep}{5pt plus 1pt}
\bibliography{submodular-auctions}
\endgroup
\end{document}